\documentclass[11pt,letterpaper]{article}
\usepackage{authblk}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The saturation number of K\string_s ∨ P\string_k}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\DeclareMathOperator{\sat}{sat}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\title{The saturation number of $K_s \vee P_k$}
\author{ Tianyu Li\thanks{Corresponding author. E-mail: lty1647@126.com}} 
\affil{ \footnotesize 

School of Mathematical Sciences, East China Normal University, Shanghai, 200241, China.}
\date{}

\begin{document}

\begingroup
\renewcommand{\textasteriskcentered}{\ensuremath{\ast}}
\renewcommand{\textdagger}{\ensuremath{\dagger}}
\maketitle
\endgroup
\vspace{-3em}
\begin{abstract}
We prove Conjecture~5.2 of Zhang, You and Zhao
(\emph{Discrete Applied Mathematics} \textbf{394} (2026), 62--80)
on the saturation number of the join of a clique and a path.
For all \(s,k\ge3\) and every \(n\ge s+a_k\), where \(a_k\) is the
threshold in the path saturation formula, we show that
\[
\sat(n,K_s\vee P_k)=\binom{s}{2}+s(n-s)+\sat(n-s,P_k).
\]
This settles the conjecture over its full range of orders.
The proof uses a sharp lower bound for clique semi-saturation
that extends a result of He, Lu, Qiu and Xu to all \(r\ge5\) and
\(n\ge r+1\). Every \(n\)-vertex \(K_r\)-semi-saturated graph
without a universal vertex has at least \((r-1)n-\binom r2\) edges,
and equality is attainable for every \(n\ge2r\).
When \(m=n-s\ge\max\{8,a_k\}\) and \(\sat(m,P_k)\le m-2\),
we also show that the extremal graphs are precisely the joins of
\(K_s\) with minimum-edge \(P_k\)-saturated graphs on \(m\) vertices.
\end{abstract}



\section{Introduction}\label{sec:intro}

All graphs in this paper are finite and simple, and all copies
are taken as subgraphs. For a graph \(G\), write \(V(G)\) and
\(E(G)\) for its vertex and edge sets, respectively, and put
\(e(G)=|E(G)|\). Let \(\overline G\) denote the complement of
\(G\) and \(\Delta(G)\) the maximum degree of \(G\).
For \(v\in V(G)\), let \(d_G(v)\), \(N_G(v)\) and \(N_G[v]\)
denote the degree, open neighborhood and closed neighborhood
of \(v\), respectively. For \(X\subseteq V(G)\), let \(G[X]\)
denote the subgraph of \(G\) induced by \(X\).
A connected component of \(G\) is called a \emph{tree component}
if it is a tree. An isolated vertex is regarded as a trivial
tree, and a tree with at least two vertices is called
\emph{nontrivial}.

For a graph \(H\) with at least one edge, a graph
\(G\) is \emph{\(H\)-saturated} if it contains no copy of \(H\), but
\(G+xy\) contains a copy of \(H\) for every nonedge \(xy\) of \(G\).
The \emph{saturation number} \(\sat(n,H)\) is the minimum number of
edges in an \(n\)-vertex \(H\)-saturated graph. We call a graph
attaining this minimum \emph{extremal} for \(H\) at order \(n\).
Erd\H{o}s, Hajnal and Moon~\cite{EHM} determined this number for cliques,
and K\'aszonyi and Tuza~\cite{KT} determined it for paths.
We refer to \cite{CFSS} for a survey.

The \emph{join} \(G_1\vee G_2\) of two vertex-disjoint graphs is
obtained by adding all edges between their vertex sets to their
disjoint union. We write \(K_0\) for the graph with no vertices,
so \(K_0\vee F=F\) for every graph \(F\).
A vertex \(v\) of an \(n\)-vertex graph \(G\)
is called a \emph{universal vertex} if it is adjacent to every
other vertex of \(G\), that is, if \(d_G(v)=n-1\). In particular,
every vertex of the \(K_s\) in \(K_s\vee F\) is universal.

Let \(P_k\) denote the path on \(k\) vertices.
For short paths, results on nearly complete graphs already give
several cases of the Zhang--You--Zhao conjecture on the saturation
number of \(K_s\vee P_k\). Indeed,
\(K_s\vee P_3\) is \(K_{s+3}\) with one edge removed, and its
saturation number for \(n\ge s+3\) is recorded in
\cite[Theorem~9(i)]{FG}. Since \(P_4\cong\overline{P_4}\),
\(K_s\vee P_4\) is obtained from \(K_{s+4}\) by deleting the edges
of a \(P_4\). Faudree and Gould determined \(\sat(n,K_s\vee P_4)\)
for \(n\ge7s+10\) in \cite[Theorem~11]{FG}.

A complementary line of work fixes the order of the clique and
allows the length of the path to vary. Hu, Ji and Cui~\cite{HJC}
studied \(K_1\vee P_k\).
Zhang, You and Zhao~\cite{ZYZ} obtained further results for
\(K_1\vee P_k\) and determined \(\sat(n,K_2\vee P_k)\)
for \(n\ge a_k+2\), where \(a_k\) is defined in \eqref{eq:ak} below.
They also characterized the extremal graphs for
\(n\ge\max\{a_k+2,10\}\).
For \(s,k\ge3\) and \(n\ge s+k\), they observed that joining \(K_s\)
to a minimum-edge \(P_k\)-saturated graph on \(n-s\) vertices gives a
\(K_s\vee P_k\)-saturated graph~\cite[Proposition~5.1]{ZYZ}.
In Conjecture~5.2 of the same paper, they proposed that this
construction is optimal for every \(n\ge s+a_k\), where
\begin{equation}\label{eq:ak}
a_k=\begin{cases}
k & 3\le k\le5,\\
3\cdot 2^{t-1}-2 & k=2t\ge6,\\
2^{t+1}-2 & k=2t+1\ge7.
\end{cases}
\end{equation}

Li, You and Zhang~\cite[Theorem~1.2]{LYZ} verified the conjecture
for \(s=3\) and asked for a characterization of the extremal graphs.
Our main theorem resolves Conjecture~5.2 of Zhang, You and
Zhao~\cite{ZYZ} for all \(s,k\ge3\), including the boundary
case \(n=s+a_k\).

\begin{theorem}[Zhang--You--Zhao conjecture]\label{thm:main}
Let \(s,k\ge3\) and \(n\ge a_k+s\), where \(a_k\) is defined in
\eqref{eq:ak}. Then
\begin{equation}\label{eq:main}
\sat(n,K_s\vee P_k)
=\binom{s}{2}+s(n-s)+\sat(n-s,P_k).
\end{equation}
\end{theorem}

To compare \eqref{eq:main} with earlier results on joins, we first
recall the path saturation formulas of K\'aszonyi
and Tuza~\cite{KT} in the form given in \cite[Theorem~2.1]{ZYZ}.
For \(m\ge a_k\),
\begin{equation}\label{eq:path-values}
\sat(m,P_k)=
\begin{cases}
\floor{m/2} & k=3,\\
m/2 & k=4\text{ and \(m\) is even},\\
(m+3)/2 & k=4\text{ and \(m\) is odd},\\
\ceil{(5m-4)/6} & k=5,\\
m-\floor{m/a_k} & k\ge6.
\end{cases}
\end{equation}

Hu, Luo and Peng~\cite{HLP} proved the corresponding
formula for \(K_s\vee F\), where \(F\) has no isolated vertices,
provided \(n\ge 3s^2-s+2\sat(n-s,F)+1\).
For \(F=P_k\) and \(m=n-s\ge a_k\), this would require
$
m-2\sat(m,P_k)\ge 3s^2-2s+1.
$
By \eqref{eq:path-values} the left-hand side is at most one, so
this criterion does not apply for \(s\ge3\).
For fixed \(s,k\) and sufficiently large \(n\), He, Lu, Qiu and
Xu~\cite[Theorem~1.9]{HLQX} obtained \eqref{eq:main} as a consequence
of their general theorem on joins. In the same range, they showed that every
extremal graph for \(K_s\vee P_k\) has at least \(s\) universal vertices. The conjecture also covers orders for which \(n-s\) is fixed
and \(s\) is arbitrarily large. For example, when \(n=s+a_k\)
and \(k\) is fixed, the path term in \eqref{eq:main} is independent
of \(s\).

To cover these orders, we prove a lower bound for clique
semi-saturation that holds uniformly in the clique size.
Our argument builds on the method of He et al.~\cite{HLQX}.
It uses vertex covers and cliques in common neighborhoods.
A \emph{vertex cover} of \(G\) is a set of vertices containing at
least one endpoint of every edge of \(G\). We use \emph{cover}
as shorthand for vertex cover and write \(\tau(G)\) for the minimum
size of a cover of \(G\). An \(i\)-element cover has exactly \(i\)
vertices and need not be minimum. We write \(\omega(G)\) for the
clique number of \(G\), with \(\omega(K_0)=0\).

For distinct vertices \(x,y\in V(G)\), a \emph{common \(K_t\)}
for \(x,y\) is a copy of \(K_t\) in \(G[N_G(x)\cap N_G(y)]\).
A graph \(G\) is \emph{\(K_r\)-semi-saturated} if, for every
nonedge \(xy\) of \(G\), the graph \(G+xy\) contains a copy of
\(K_r\) using \(xy\). Equivalently, every pair of nonadjacent
vertices of \(G\) has a common \(K_{r-2}\). Recall also that an
\(n\)-vertex graph \(G\) has no universal vertex if and only if
\(\Delta(G)\le n-2\).

\begin{theorem}\label{thm:semi}
Let \(r\ge5\) and \(n\ge r+1\). Every \(n\)-vertex
\(K_r\)-semi-saturated graph \(G\) with \(\Delta(G)\le n-2\) satisfies
\begin{equation}\label{eq:semi}
e(G)\ge (r-1)n-\binom{r}{2}.
\end{equation}
For every \(n\ge2r\), equality is attainable.
\end{theorem}

He, Lu, Qiu and Xu~\cite[Theorem~1.7]{HLQX} proved that, for
fixed \(r\ge5\) and sufficiently large \(n\), the minimum number
of edges under this degree restriction is \((r-1)n-\binom r2\).
Theorem~\ref{thm:semi} extends their lower bound to every
\(n\ge r+1\). Together with their construction, recalled at the
end of Section~\ref{sec:semiproof}, this determines the minimum
for every \(n\ge2r\). The lower bound for smaller orders is
essential to our application. Indeed, at \(n=s+a_k\) we take
\(r=s+2\), so \(n<2r\) whenever \(s\ge a_k-3\).

For general \(n\ge s+a_k\), put \(m=n-s\). Every edge of
\(K_s\vee P_k\) lies in a copy of \(K_{s+2}\). Hence adding any
nonedge to a \(K_s\vee P_k\)-saturated graph \(G\) creates a
\(K_{s+2}\) containing the added edge. Thus \(G\) is
\(K_{s+2}\)-semi-saturated. If \(G\) has no universal vertex,
Theorem~\ref{thm:semi} gives \(e(G)\ge\binom{s}{2}+sm+m-1\).
By \eqref{eq:path-values}, this lower bound is at least the number
of edges in the proposed join construction. If \(G\) has a universal
vertex, deleting it reduces both \(n\) and \(s\) by one and leaves
\(m\) unchanged. This gives an induction on \(s\) starting at \(s=2\).

When \(\sat(m,P_k)<m-1\), the lower bound for graphs without a
universal vertex strictly exceeds the number of edges in the join
construction. Hence every extremal graph has a universal vertex. Repeating the argument
reduces the characterization of extremal graphs to the case \(s=2\).

\begin{corollary}\label{cor:structure}
Let \(s,k\ge3\), \(m=n-s\ge\max\{8,a_k\}\), and
\(\sat(m,P_k)\le m-2\). An \(n\)-vertex \(K_s\vee P_k\)-saturated
graph has minimum size if and only if it is isomorphic to
\(K_s\vee F\) for some \(m\)-vertex \(P_k\)-saturated graph \(F\)
with \(e(F)=\sat(m,P_k)\).
\end{corollary}

For \(m\ge\max\{8,a_k\}\), the condition \(\sat(m,P_k)\le m-2\) in
Corollary~\ref{cor:structure} holds precisely when \(3\le k\le5\)
or \(k\ge6\) and \(m\ge2a_k\), by \eqref{eq:path-values}.
In particular, the corollary answers the extremal graph question
in \cite{LYZ} for \(s=3\) in these ranges.
For \(k\ge6\) and \(a_k\le m<2a_k\), we have \(\sat(m,P_k)=m-1\).
The bound in Theorem~\ref{thm:semi} then coincides with the size
of the join construction. The argument still determines the
saturation number but leaves open whether all extremal graphs
at these orders have the stated form.
The hypothesis \(m\ge8\) in Corollary~\ref{cor:structure}
also plays a role for short paths. Even when
\(\sat(m,P_k)<m-1\), the characterization of extremal graphs
can fail for smaller \(m\).
For \(k=m=3\), we have \(\sat(m,P_k)=m-2\). A graph of order \(s+3\) is
\(K_s\vee P_3\)-saturated precisely when its complement has two edges, since
the forbidden graph is \(K_{s+3}\) with one edge removed. In particular,
deleting two disjoint edges from \(K_{s+3}\) gives an extremal graph with only \(s-1\)
universal vertices.

Section~\ref{sec:tools} recalls two results on graph joins and
develops the counting estimates for clique semi-saturation.
In Section~\ref{sec:semiproof} we prove Theorem~\ref{thm:semi}.
Section~\ref{sec:transfer} then combines this bound with the
results on joins to prove Theorem~\ref{thm:main} and
Corollary~\ref{cor:structure}.

\section{Preliminaries and auxiliary lemmas}\label{sec:tools}

We begin with two results on graph joins that we will use in
Section~\ref{sec:transfer}.
The first result, due to Hu, Ji and Cui~\cite{HJC}, explains
how deleting a universal vertex affects saturation for a join.
See also \cite[Lemma~2.3]{ZYZ} and \cite[Lemma~4.2]{HLQX}.

\begin{lemma}\label{lem:peel}
Let \(F\) and \(G\) be graphs, let \(s\ge1\), and suppose that
\(u\) is a universal vertex of \(G\).
Then \(G\) is \(K_s\vee F\)-saturated if and only if \(G-u\) is
\(K_{s-1}\vee F\)-saturated.
\end{lemma}

\begin{proof}
We first show that \(G\) contains a copy of \(K_s\vee F\)
if and only if \(G-u\) contains a copy of \(K_{s-1}\vee F\).
Indeed, adjoining \(u\) to a copy of \(K_{s-1}\vee F\)
in \(G-u\) gives a copy of \(K_s\vee F\) in \(G\).
Conversely, suppose that \(G\) contains a copy of \(K_s\vee F\).
Let \(X\) and \(Y\) be the vertex sets corresponding to
\(K_s\) and \(F\) in this copy, respectively.
If \(u\notin Y\), deleting \(u\) when \(u\in X\), or any
vertex of \(X\) otherwise, leaves a copy of \(K_{s-1}\vee F\)
in \(G-u\). If \(u\in Y\), choose any \(x\in X\).
Since \(x\) is adjacent to every vertex of
\(Y\setminus\{u\}\), replacing \(u\) by \(x\) in the copy
of \(F\) yields another copy of \(F\) in \(G-u\).
Moreover, every vertex of \(X\setminus\{x\}\) is adjacent
to all vertices of \((Y\setminus\{u\})\cup\{x\}\).
Thus these two sets together form a copy of
\(K_{s-1}\vee F\) in \(G-u\).

It follows that \(G\) is \(K_s\vee F\)-free if and only if
\(G-u\) is \(K_{s-1}\vee F\)-free. Since \(u\) is universal
in \(G\), the graphs \(G\) and \(G-u\) have exactly the same
nonedges. For every such nonedge \(xy\), the vertex \(u\)
remains universal in \(G+xy\). Applying the above argument
to \(G+xy\) and noting that \((G+xy)-u=(G-u)+xy\), we obtain
that \(G+xy\) contains a copy of \(K_s\vee F\) if and only if
\((G-u)+xy\) contains a copy of \(K_{s-1}\vee F\).
The result now follows from the definition of saturation.
\end{proof}

Whenever a universal vertex is available, Lemma~\ref{lem:peel}
reduces both the host order and the clique order by one, leaving
their difference unchanged. For paths, we
stop at clique order two and use the following theorem of Zhang,
You and Zhao. Its second assertion accounts for the requirement
\(m\ge8\) in Corollary~\ref{cor:structure}.

\begin{theorem}[Zhang, You and Zhao, {\cite[Theorem~1.1]{ZYZ}}]\label{thm:basecase}
Let \(k\ge3\) and \(m\ge a_k\). Then
\(\sat(m+2,K_2\vee P_k)=1+2m+\sat(m,P_k)\).
If \(m+2\ge10\), the extremal graphs are precisely the graphs
\(K_2\vee F\) with \(F\) a minimum-edge \(P_k\)-saturated graph
on \(m\) vertices.
\end{theorem}

We turn to clique semi-saturation. For the remainder of this
section and throughout Section~\ref{sec:semiproof}, let \(G\) be an
\(n\)-vertex \(K_r\)-semi-saturated graph without a universal vertex,
as in Theorem~\ref{thm:semi}. Set \(s=r-2\ge3\) and
\(L=(s+1)n-\binom{s+2}{2}\). By \(K_r\)-semi-saturation, every
pair of nonadjacent vertices of \(G\) has a common \(K_s\).
To compare \(e(G)\) with \(L\), we count edges around a vertex
\(v\) of minimum degree. 
Choose a vertex \(v\) of minimum degree in \(G\) and write
\(d_G(v)=s+i\). Set \(A=N_G(v)\), \(B=V(G)\setminus N_G[v]\)
and \(b=|B|\). Since \(v\) is not universal, we have \(b\ge1\).
The partition \(\{v\},A,B\) gives \(n=s+i+b+1\). Since \(v\)
has minimum degree in \(G\), it has maximum degree in
\(\overline G\), so \(\Delta(\overline G)=b\).
Let \(D=\overline{G[A]}\) and, for each \(x\in B\), put
\(R_x=A\setminus N_G(x)\).
For \(x\in B\), let \(S_x\) be the vertex set of a common \(K_s\)
for \(v,x\). Then \(S_x\subseteq A\setminus R_x\).
Since \(S_x\) is independent in \(D\), the set \(A\setminus S_x\)
is a vertex cover of \(D\) of size \(i\) containing \(R_x\).
If \(i=0\), this argument makes \(A\) a clique complete to \(B\),
so every vertex of \(A\) is universal in \(G\), a contradiction. In the sequel, we assume that $i>0$.

The covers \(A\setminus S_x\) all have size \(i\), although
\(\tau(D)\) may be smaller. If a cover excludes a
vertex \(u\), it must contain \(N_D(u)\). To apply this observation,
we first identify the vertices that belong to every cover of size \(i\).
Let \(T\) be the set of vertices belonging to every \(i\)-element
vertex cover of \(D\). Write \(c=|T|\), \(j=i-c\), and
\(D_0=D[A\setminus T]\). A \(j\)-element cover of \(D_0\) extends
to an \(i\)-element cover of \(D\) by adjoining \(T\), and every
\(i\)-element cover of \(D\) arises in this way. In particular, each
vertex \(u\) of \(D_0\) is omitted by some \(j\)-element cover.
That cover contains all neighbors of \(u\) in \(D_0\), so
\(\Delta(D_0)\le j\). Also, \(\Delta(D)\le b\) because \(D\) is
an induced subgraph of \(\overline G\). If \(e_\times\) counts the
edges of \(D\) between \(T\) and \(A\setminus T\), then
\(e_\times\le cb\).

We count the edges between \(A\) and \(B\) according to whether
their endpoint in \(A\) belongs to \(T\). For each \(x\in B\), the
set \(A\setminus S_x\) contains \(T\), so \(S_x\subseteq A\setminus T\).
In particular, \(x\) has at least \(s\) neighbors in \(A\setminus T\).
Let \(p_x=|N_G(x)\cap(A\setminus T)|-s\) and put
\(P=\sum_{x\in B}p_x\). Since \(|A\setminus T|=s+j\), we have
\(p_x=j-|R_x\setminus T|\ge0\). If \(p_x=0\), then
\(R_x\setminus T\) has size \(j\) and is contained in the
\(j\)-element cover \((A\setminus S_x)\setminus T\) of \(D_0\).
Hence \(R_x\setminus T\) itself is a \(j\)-element vertex cover
of \(D_0\).
For \(t\in T\), let \(q_t=|N_G(t)\cap B|\) and put
\(Q=\sum_{t\in T}q_t\). There are \(sb+P\) edges between \(B\)
and \(A\setminus T\) and \(Q\) edges between \(B\) and \(T\).
Counting the same edges at their endpoints in \(B\) gives
\(\sum_{x\in B}(s+i-|R_x|)=sb+P+Q\), and hence
\(\sum_{x\in B}(i-|R_x|)=P+Q\).

Since \(d_G(x)=s+i-|R_x|+d_{G[B]}(x)\) for \(x\in B\), and
\(d_G(t)=s+i-d_D(t)+q_t\) for \(t\in T\), the minimum-degree condition $d_G(v)\le d_G(u)$ for $u\in V(G)$ gives
\begin{equation}\label{eq:degree}
d_{G[B]}(x)\ge |R_x|\quad (x\in B),
\qquad
q_t\ge d_D(t)\quad (t\in T).
\end{equation}
The induced subgraph \(G[N_G[v]]\) has \(\binom{s+i+1}{2}-e(D)\) edges.
Adding the \(sb+P+Q\) edges between \(A\) and \(B\) and the edges
of \(G[B]\), then subtracting \(L\), yields
\begin{equation}\label{eq:exact}
e(G)-L=\binom{i}{2}-b-e(D)+e(G[B])+P+Q.
\end{equation}
Summing the two inequalities in \eqref{eq:degree} over \(B\) and
\(T\), respectively, gives \(2e(G[B])\ge ib-P-Q\) and
\(Q\ge2e(D[T])+e_\times\). Using these bounds in \eqref{eq:exact}
and decomposing \(e(D)=e(D_0)+e(D[T])+e_\times\), we obtain
\begin{equation}\label{eq:mainbound}
e(G)-L\ge
\binom{i}{2}+\left(\frac j2-1\right)b-e(D_0)
+\frac{P+cb-e_\times}{2}.
\end{equation}
Since \(e_\times\le cb\) and \(P\ge0\), the last term in
\eqref{eq:mainbound} is nonnegative. We also use
the degree bound \(2e(G)\ge(s+i)n\). Since
\((s+i)n-2L=i(i-1)-b(s-i+2)\), this gives
\begin{equation}\label{eq:handshake}
b(s-i+2)\le i(i-1)\quad\Longrightarrow\quad e(G)\ge L.
\end{equation}
As \(e(G)-L\) is an integer, it suffices to prove \(e(G)-L\ge-1/2\).

For \(j\le1\), the exact count \eqref{eq:exact} allows us to
compare the contributions of individual components of \(G[B]\).
For \(j\ge2\), the term \((j/2-1)b\) in \eqref{eq:mainbound}
is nonnegative, so an upper bound on \(e(D_0)\) often suffices.
In either range, \eqref{eq:handshake} settles the case of sufficiently
large minimum degree.
When the estimate in \eqref{eq:mainbound} falls short, we will
count common neighbors in \(B\) of the endpoints of edges of \(D_0\) to bound \(P\) from below.
For each \(uw\in E(D_0)\), the relevant parameter is the clique
number of the subgraph of \(G\) induced by the common neighbors
of \(u,w\) in \(A\).

\begin{lemma}\label{lem:common-clique}
For \(uw\in E(D)\), write \(W_{uw}=A\cap N_G(u)\cap N_G(w)\) and
\(\omega_{uw}=\omega(G[W_{uw}])\).
If \(\omega_{uw}\le s-2\), every common \(K_s\) for \(u,w\) contains
at least \(s-\omega_{uw}\) vertices of \(B\).
If \(uw\in E(D_0)\), then every \(x\in B\cap N_G(u)\cap N_G(w)\)
satisfies \(p_x\ge1\). In particular, if \(uw\in E(D_0)\) and \(\omega_{uw}\le s-2\), then
\(P\ge s-\omega_{uw}\).
\end{lemma}

\begin{proof}
If \(\omega_{uw}\le s-2\), any clique in \(G[W_{uw}\cup\{v\}]\) has at
most \(\omega_{uw}+1<s\) vertices. Hence a common \(K_s\) meets \(B\)
and omits \(v\), which has no neighbors in \(B\). At most
\(\omega_{uw}\) vertices of the clique lie in \(A\).
Now let \(uw\in E(D_0)\) and let \(x\in B\) be adjacent in \(G\) to
both endpoints. The set \(R_x\setminus T\) contains neither \(u\) nor
\(w\), so it is not a vertex cover of \(D_0\). Thus \(p_x\ge1\).
When \(\omega_{uw}\le s-2\), summing over the vertices of \(B\) in
a common \(K_s\) gives the claimed lower bound on \(P\).
\end{proof}

The following count combines the contributions from different
nonedges of \(G[A]\).

\begin{lemma}\label{lem:incidence}
Suppose \(c = 0\) and put \(E = \{ uw \in E(D) : \omega_{uw} \leq s-2 \}\).
  Then
$
  iP \geq \sum_{uw \in E} (s - \omega_{uw}).
$
\end{lemma}

\begin{proof}
For each \(x\in B\), set \(A_x=N_G(x)\cap A\), and let
\[
\mathcal P=\{(uw,x):uw\in E,\ x\in B,\ \{u,w\}\subseteq A_x\}.
\]
By Lemma~\ref{lem:common-clique}, each \(uw\in E\) occurs in at least
\(s-\omega_{uw}\) such pairs. For a fixed \(x\in B\), the number
of pairs with second coordinate \(x\) is
\(\lvert E\cap E(D[A_x])\rvert\).
Since \(S_x\subseteq A_x\) is independent in \(D\),
\(A_x\setminus S_x\) covers \(D[A_x]\). This cover has size
\(p_x\), as \(c=0\). Moreover, \(\Delta(D)\le i\), so
\(e(D[A_x])\le i p_x\). Consequently,
\[
\sum_{uw\in E}(s-\omega_{uw})
\le |\mathcal P|
=\sum_{x\in B}\lvert E\cap E(D[A_x])\rvert
\le\sum_{x\in B}e(D[A_x])
\le iP .
\]
\end{proof}

If \(D=K_{i,i}\) on \(A\), then \(s=i\) and the two parts are
disjoint \(i\)-element vertex covers of \(D\). Thus \(c=0\), and every edge \(uw\)
of \(D\) satisfies \(W_{uw}=\varnothing\).
Lemma~\ref{lem:incidence} gives \(iP\ge i^3\), whence
\begin{equation}\label{eq:bipartite-incidences}
D=K_{i,i}\text{ on }A,\ s=i \quad\Longrightarrow\quad P\ge i^2 .
\end{equation}

We next record two properties of vertex covers for use when
\(j\ge2\). The first lemma bounds the number of nonisolated
vertices of \(D_0\) when its \(j\)-element covers are minimum.
The second gives a lower bound on \(P\) when \(T=\varnothing\)
and several vertices of \(D\) have degree \(i\).

\begin{lemma}\label{lem:min-cover}
Suppose \(\tau(D_0)=j\). Then \(D_0\) has at most \(2j\) nonisolated
vertices, and
\begin{equation}\label{eq:hajnal}
s\le j+e_\times.
\end{equation}
If \(e(D_0)=j^2\), the nonisolated vertices of \(D_0\) induce \(K_{j,j}\).
\end{lemma}

\begin{proof}
Let \(p\) be the number of nonisolated vertices of \(D_0\). Since
\(\tau(D_0)=j\), its minimum covers are exactly its \(j\)-element
covers, whose intersection is empty. Every nonisolated vertex
belongs to some minimum cover. Otherwise each of its neighbors
would belong to all minimum covers. Let \(U_0\) be the set of nonisolated vertices of \(D_0\).
For each minimum cover \(C\) of \(D_0\), the set \(U_0\setminus C\)
is a maximum independent set of \(D_0[U_0]\) of size \(\alpha=p-j\).
These independent sets have empty intersection.

Hajnal's inequality~\cite{Haj} says that the sizes of the union
and intersection of a family of maximum independent sets sum
to at least \(2\alpha\). For completeness, let \(U\) and \(I\)
denote the union and intersection of the sets already chosen,
and add another maximum independent set \(W\).
Because no vertex of \(I\) has a neighbor in \(U\), the set
\((W\cap U)\cup(I\setminus W)\) is independent and has size at most
\(|W|\). Hence \(|W\setminus U|\ge |I\setminus W|\), so adding
\(W\) does not decrease the sum of the two sizes. For a family consisting of one set, the sum is \(2\alpha\). In our family the union has size at most \(p\)
and the intersection is empty, giving \(p\ge2(p-j)\)
and thus \(p\le2j\).

No isolated vertex of \(D_0\) belongs to a minimum vertex cover of \(D_0\).
Because every \(R_x\setminus T\) is contained in such a cover,
these isolated vertices are complete to \(B\) in \(G\).
Each must have a neighbor in \(T\) in \(D\), since otherwise it
would be universal in \(G\). Their number is \(s+j-p\), so
\(e_\times\ge s+j-p\ge s-j\), proving \eqref{eq:hajnal}.

If \(e(D_0)=j^2\), the bounds \(p\le2j\) and \(\Delta(D_0)\le j\)
force \(p=2j\) and degree \(j\) at each nonisolated vertex.
An independent set of size \(p-j=j\) among these vertices is
then complete in \(D_0\) to the other \(j\) vertices.
These \(j^2\) edges account for every edge of \(D_0\).
\end{proof}

\begin{lemma}\label{lem:degree-in-cover}
Suppose \(c=0\). The vertices of any independent set of \(h\ge2\)
vertices of degree \(i\) in \(D\) have the same \(D\)-neighborhood,
and the existence of such a set implies \(P\ge h\).
Moreover, every \(t\)-element vertex cover of \(D\) contains an
independent set of vertices of degree \(i\) of size at least
\begin{equation}\label{eq:twins}
t-\bigl(it-e(D)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let \(S\) be an independent set of \(h\ge2\) vertices of degree \(i\),
and take \(a\in S\). As \(T=\varnothing\), some \(i\)-element
cover omits \(a\). That cover must equal \(N_D(a)\), so it omits
all of \(S\) and contains the neighborhood of every vertex in \(S\).
All those neighborhoods have size \(i\) and therefore equal \(N_D(a)\).
Choose \(u\in N_D(a)\). Since \(S\subseteq N_D(u)\) and
\(W_{au}=A\setminus(N_D(a)\cup N_D(u))\), we have
\(W_{au}\cap(S\cup N_D(a))=\varnothing\). The sets \(S\) and
\(N_D(a)\) are disjoint, so \(|W_{au}|\le(s+i)-(h+i)=s-h\).
As \(D=D_0\), Lemma~\ref{lem:common-clique} gives \(P\ge h\).

Now let \(C\) be any \(t\)-element vertex cover of \(D\).
Since \(C\) is a vertex cover, the sum of the degrees in \(D\)
over \(C\) counts every edge of \(D[C]\) twice and every edge
between \(C\) and \(A\setminus C\) once. Thus
$
\sum_{y\in C}\bigl(i-d_D(y)\bigr)+e(D[C])=it-e(D).
$
Here \(\Delta(D)\le i\), since \(c=0\) and \(j=i\).
First discard from \(C\) all vertices of degree less than \(i\)
in \(D\). Each discarded vertex contributes at least one to
\(\sum_{y\in C}(i-d_D(y))\). Next, for
each edge of \(D\) whose endpoints both remain in \(C\), discard one endpoint. This removes at
most \(e(D[C])\) additional vertices.
The remaining set is independent, has all its vertices of
degree \(i\), and satisfies \eqref{eq:twins}.
\end{proof}

We conclude the analysis of the minimum-degree partition with
two properties of the tree components of \(G[B]\). These will
be useful when \(j\le1\), since each tree has one fewer edge
than vertices and we must account for this difference by counting
edges between \(B\) and \(T\).

\begin{lemma}\label{lem:trees}
Let \(C\) be a tree component of \(G[B]\).
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item If \(j=1\) and \(p_x=0\) for every \(x\in V(C)\), then
\(|V(C)|\ge2\) and each leaf of \(C\) is complete to \(T\).
\item If \(t\in T\) satisfies \(\omega(G[N_G(t)\cap A])\le s-2\),
then \(t\) is complete to \(V(C)\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), each \(x\in V(C)\) satisfies
\(d_C(x)\ge |R_x|\ge |R_x\setminus T|=1\) by \eqref{eq:degree}.
For a leaf, equality holds throughout, so \(R_x\cap T=\varnothing\).
For (ii), suppose \(tx\notin E(G)\) for some \(x\in V(C)\). A common \(K_s\)
for \(t,x\) omits \(v\) and uses at most \(s-2\) vertices of \(A\).
Its vertices in \(B\) lie in \(N_C(x)\), which is independent
because \(C\) is a tree. Thus at most one vertex of the clique lies in \(B\),
giving at most \(s-1\)
vertices in total, a contradiction.
\end{proof}

\section{Proof of Theorem~\ref{thm:semi}}\label{sec:semiproof}

We retain the notation for the minimum-degree partition introduced
in Section~\ref{sec:tools}. The proof of
the lower bound begins with the minimum-degree case \(i=1\), in
which a single vertex covers all edges of \(D\). For \(i\ge2\),
the sign of the factor \(j/2-1\) in \eqref{eq:mainbound}
determines our approach. When \(j\le1\), we use \eqref{eq:exact}
to count edges in the components of \(G[B]\). When \(j\ge2\),
we use vertex covers to estimate \(e(D_0)\), treating the exceptional
six-vertex configuration at the end of this case.

\begin{proof}[Proof of Theorem~\ref{thm:semi}]
We first prove \(e(G)\ge L\). Since \(i\ge1\) and \(0\le j\le i\),
the following three cases are exhaustive and mutually exclusive.

\medskip
\noindent\textbf{Case 1.} \(\boldsymbol{i=1}\).
Then \(d_G(v)=r-1\) and \(D\) has a one-vertex cover.
Following \cite[Section~4, Case~2]{HLQX}, we distinguish whether
\(D\) is edgeless. If it is, each vertex of \(B\) has at most one
nonneighbor in \(A\). For \(x\in B\) with \(R_x=\{a\}\),
we call \(a\) the \emph{type} of \(x\). Every vertex of \(A\) occurs as a type,
since otherwise it would be universal in \(G\). Two vertices of
different types have exactly \(s-1\) common neighbors in \(A\).
If they are nonadjacent, their common \(K_s\) must therefore
meet \(B\). Thus vertices of different types are at distance at
most two in \(G[B]\). It follows that all vertices with a type
belong to a single component of \(G[B]\).

We claim that every tree component of \(G[B]\) contains a vertex
complete to \(A\). Otherwise, some tree component consists entirely
of vertices with a type and hence contains every type. For two
vertices of distinct types at distance two in this tree, their
unique common neighbor in the tree must be adjacent to all their
\(s-1\) common neighbors in \(A\) to form a common \(K_s\).
Its type must therefore agree with one of the two endpoint types.
Choose three vertices of distinct types in this tree. Since their pairwise
distances are at most two, the minimal subtree containing them is
either a path on three vertices or a star with the chosen vertices
as its three leaves. In the path, the middle vertex would have the same type
as one of the endpoints, contrary to our choice. In the star, the
type of the center would have to belong to all three pairs of leaf
types, whose intersection is empty.

Each tree component therefore contributes at least one to
\(\sum_{x\in B}(1-|R_x|)\), compensating for the difference
between its order and its size. Every other component has at
least as many edges as vertices. Hence
\(e(G[B])+\sum_{x\in B}(1-|R_x|)\ge b\), and \eqref{eq:exact}
gives \(e(G)\ge L\) because \(e(D)=0\).

Suppose now that \(D\) has at least one edge. Since one vertex covers all
its edges, \(D\) is a star together with possible isolated vertices.
An isolated vertex of \(D\) belongs to no one-vertex cover and
hence to none of the sets \(R_x\). Such a vertex would be universal
in \(G\). Thus \(D\cong K_{1,s}\), with center \(a\) and leaf set
\(S\). Since \(\{a\}\) is the unique one-vertex cover of \(D\),
every vertex of \(B\) is adjacent in \(G\) to every vertex of \(S\).
To count the edges of \(G[B]\), set \(Y=N_G(a)\cap B\) and
\(X=B\setminus Y\). For \(u\in S\), the common neighborhood of
\(a,u\) is \(\{v\}\cup Y\). As \(v\) has no neighbors in \(Y\),
\(G[Y]\) contains a \(K_s\). Moreover, for each \(x\in X\),
every common \(K_s\) for \(a,x\) lies in \(G[Y]\). Thus each \(x\in X\) has at least \(s\) neighbors in \(Y\).
Counting the edges of a fixed \(K_s\) in \(G[Y]\) and the edges between \(X\)
and \(Y\) gives \(e(G[B])\ge\binom{s}{2}+s|X|\ge s+|X|\).
Since \(e(D)=s\), \(b=|X|+|Y|\) and
\(\sum_{x\in B}(1-|R_x|)=|Y|\), the desired bound follows
from \eqref{eq:exact}.

\medskip
\noindent\textbf{Case 2.} \(\boldsymbol{i\ge2}\) and \(\boldsymbol{j\le1}\).
Let \(\ell\) count the number of tree components of \(G[B]\) for which
\(p_x=0\) for every $x$ in the tree component. A component containing a cycle has at least as many edges
as vertices, while a tree with a positive \(p_x\) contributes
at least its order to \(e(G[B])+P\). Thus \(e(G[B])+P\ge b-\ell\),
and by \eqref{eq:exact} it suffices to prove
\begin{equation}\label{eq:trees}
Q\ge e(D)-\binom{i}{2}+\ell.
\end{equation}
We have \(e(D_0)\le j^2\le1\), since \(D_0\) has a \(j\)-element
cover and maximum degree at most \(j\). Also,
\(Q\ge e(D)-e(D_0)\) by \eqref{eq:degree}. These estimates give
\eqref{eq:trees} whenever \(\ell\le\binom{i}{2}-e(D_0)\).
Since \(\binom{i}{2}\ge e(D_0)\), it is enough to consider the case that $\ell \ge 1$. We use
Lemma~\ref{lem:trees} to estimate the contribution of these
components to \(Q\).

A vertex of sufficiently large degree in \(D\) allows us to count
neighbors in the tree components and in a component containing a
cycle separately. Suppose that \(d_D(t)\ge i+2\) for some \(t\in T\).
Then \(|N_G(t)\cap A|=s+i-1-d_D(t)\le s-3\), so by
Lemma~\ref{lem:trees}(ii), \(t\) is adjacent to every vertex of
every tree component of \(G[B]\). Each tree counted by \(\ell\)
has at least \(1+j\) vertices by Lemma~\ref{lem:trees}(i) when
\(j=1\) and trivially when \(j=0\). On the other hand, for any
\(u\in N_D(t)\), Lemma~\ref{lem:common-clique} gives at least
\(d_D(t)-i+1\ge3\) vertices of \(B\) in a common \(K_s\) for
\(t,u\). These vertices form a clique of order at least three in \(G[B]\)
and hence lie in a component distinct from every tree counted by \(\ell\).
Thus \(q_t\ge(1+j)\ell+d_D(t)-i+1\).
Using \(q_{t'}\ge d_D(t')\) for \(t'\in T\setminus\{t\}\) gives
\[
Q\ge \sum_{t'\in T}d_D(t')-i+1+(1+j)\ell
  \ge e(D)-e(D_0)-i+1+(1+j)\ell.
\]
This proves \eqref{eq:trees} if
\(\binom{i}{2}\ge i-1+e(D_0)\). In the only remaining case,
\(i=2\) and \(e(D_0)=j=1\), the additional term \(j\ell\ge1\)
gives the required bound.

For the rest of the argument with \(j\le1\), we may assume
\(d_D(t)\le i+1\) for every \(t\in T\). We first treat \(j=1\), so \(|T|=i-1\). Each tree
counted by \(\ell\) has two distinct leaves complete to \(T\)
by Lemma~\ref{lem:trees}(i). Consequently \(Q\ge2(i-1)\ell\).
For \(i\ge3\), we also have \(e(D)\le(i-1)(i+1)+1=i^2\),
since \(|T|=i-1\) and \(e(D_0)\le1\). The earlier bound on \(Q\)
settles \(\ell\le\binom{i}{2}-e(D_0)\). Otherwise
\(\ell\ge\binom{i}{2}\), and
\[
Q-\ell\ge(2i-3)\ell
 \ge(2i-3)\binom{i}{2}
 \ge i^2-\binom{i}{2}
 \ge e(D)-\binom{i}{2}.
\]

Let \(i=2\) and write \(T=\{t\}\). If \(D_0\) is edgeless,
then \(e(D)\le3\). For \(\ell=1\) use \(Q\ge e(D)\), and for
\(\ell\ge2\) use \(Q-\ell\ge\ell\ge e(D)-1\).
Suppose instead that \(D_0\) has the single edge \(uw\).
For each vertex \(x\) in a tree counted by \(\ell\), the set
\(R_x\setminus T\) is a one-element vertex cover of \(D_0\),
so it equals either \(\{u\}\) or \(\{w\}\).
We show that only one such tree can occur.

Suppose that two such trees exist, and choose \(x\) in one and
\(y\) in the other. They are nonadjacent and have no common
neighbor in \(B\). Since neither is adjacent to \(v\), every common \(K_s\) for
\(x,y\) lies in \(G[A]\). The vertex set of any \(K_s\) in \(G[A]\)
is disjoint from \(T\), since its complement in \(A\) is an
\(i\)-element vertex cover of \(D\). Thus \(R_x\setminus T=R_y\setminus T\).
Otherwise \(x,y\) would have only \(s-1\) common neighbors in
\(A\setminus T\).
Varying \(x,y\) and interchanging \(u,w\) if necessary, we may assume that \(R_x\setminus T=\{u\}\)
for every vertex \(x\) of either component. Fix such an \(x\).
Then no neighbor of \(x\) in \(B\) is adjacent to \(u\) in \(G\). A common
\(K_s\) for \(x,u\) would therefore have to consist of all \(s\)
neighbors of \(x\) in \(A\setminus T\). One of these is \(w\),
but \(uw\notin E(G)\). This contradiction proves \(\ell=1\).

Let \(C\) be the unique tree counted by \(\ell\). It remains to prove
\(q_t\ge d_D(t)+1\), since \(Q=q_t\) and \(e(D)=d_D(t)+1\).
The isolated vertices of \(D_0\) lie in no one-vertex cover
of \(D_0\), so they are complete to \(B\) in \(G\).
They are therefore nonadjacent to \(t\) in \(G\), as any one
adjacent to \(t\) would be universal. Thus \(N_G(t)\cap A\subseteq\{u,w\}\).
Since \(uw\notin E(G)\), we have \(\omega(G[N_G(t)\cap A])\le1\).
By Lemma~\ref{lem:trees}(ii), \(t\) is adjacent in \(G\) to every
vertex of \(C\). Fix an isolated vertex \(z\) of \(D_0\), which exists
since \(D_0\) has \(s+1\) vertices and only one edge. Then Lemma~\ref{lem:common-clique}
forces at least \(s-1\) vertices of \(B\) in a common \(K_s\)
for \(t,z\). If \(s\ge4\), those vertices lie in a component
containing a cycle, so \(q_t\ge2+(s-1)>d_D(t)\).

For \(s=3\), every common \(K_3\) for \(t,z\) contains at least
two vertices of \(B\). Two such vertices could lie in \(C\). Suppose for a contradiction
that \(q_t\le d_D(t)\le3\). Since \(t\) is complete to \(V(C)\), the tree has
two or three vertices. Label each \(x\in V(C)\) by the unique
element of \(R_x\setminus T\). Every vertex of \(C\) has a neighbor
in \(C\) with a different label. Indeed, if \(x\) and all its
neighbors in \(C\) have label \(u\), then \(x,u\) have no common
neighbor in \(B\). As above, a common \(K_s\) for \(x,u\) would
have to contain \(w\), contradicting \(uw\notin E(G)\).
The same argument applies with \(u\) and \(w\) interchanged.
Now \(C\) is either \(K_2\) or \(P_3\), so each edge has a leaf
as an endpoint. The unique neighbor of that leaf must have the
other label. Hence every edge joins vertices of different labels.

Now a common \(K_3\) for \(t,z\) needs two adjacent vertices in
\(N_G(t)\cap B\). At most one vertex of this set lies outside \(C\),
so those two adjacent vertices must form an edge of \(C\).
The edge has no third vertex completing a triangle in \(G[B]\),
and neither \(u\) nor \(w\) is adjacent to both its endpoints.
Since \(N_G(t)\cap A\subseteq\{u,w\}\) and \(v\) has no
neighbors in \(B\), no third vertex in \(N_G(t)\cap N_G(z)\)
can complete the triangle. Thus \(q_t\ge d_D(t)+1\), establishing \eqref{eq:trees}.

It remains to establish \eqref{eq:trees} when \(j=0\), still under
the assumption that \(d_D(t)\le i+1\) for all \(t\in T\).
Every tree component of \(G[B]\) is now counted by \(\ell\). Indeed, \(D_0\) is edgeless, \(|T|=i\), and \(p_x=0\) for all
\(x\in B\). An isolated vertex of \(G[B]\) is complete to \(T\),
by \eqref{eq:degree}. In a nontrivial tree, two leaves contribute
at least \(2(i-1)\ge i\) to \(Q\). Thus \(Q\ge i\ell\), and
\(Q\ge e(D)\) settles \eqref{eq:trees} whenever \(\ell\le\binom{i}{2}\).
Since \(T\) covers \(D\), we also have \(e(D)\le i(i+1)\). If \(i\ge4\) and \(\ell>\binom{i}{2}\), then
\[
Q-\ell\ge(i-1)\ell
 \ge(i-1)\left(\binom{i}{2}+1\right)
 \ge i(i+1)-\binom{i}{2}
 \ge e(D)-\binom{i}{2}.
\]

For \(i=3\), we have \(e(D)\le12\), so \(Q\ge3\ell\) suffices for
\(\ell\ge4\) except when \(\ell=4\) and \(e(D)=12\).
To obtain the required bound \(Q\ge13\) in this exceptional case, note that a nontrivial tree contributes at least four to \(Q\), while each of the other three contributes at least three. If each tree is a single vertex and \(Q=12\),
then all edges from \(T\) to \(B\) end at those four isolated
vertices of \(G[B]\). Also \(e(D)=12\) forces \(d_D(t)=4\) for
every \(t\in T\). For \(u\in N_D(t)\), the bound
\(|N_G(t)\cap A|=s-2\) and Lemma~\ref{lem:common-clique} force two
adjacent vertices in \(N_G(t)\cap B\), a contradiction.

It remains to prove \eqref{eq:trees} for \(j=0\) and \(i=2\).
We now need to distinguish the two vertices of \(T\). Let \(T=\{t,t'\}\) and \(S=A\setminus T\). For
\(a\in\{t,t'\}\), write \(S_a=N_G(a)\cap S\) and \(h_a=s-|S_a|\).
In \(G\), the set \(S\) is a clique complete to \(B\). Thus
\(S_t\cap S_{t'}=\varnothing\), since a vertex in the intersection
would be universal, and \(h_t+h_{t'}\ge s\).
Both \(h_t\) and \(h_{t'}\) are at least two. Indeed, if \(t\)
has only one \(D\)-neighbor in \(S\), then that neighbor together
with \(t'\) covers \(D\). If \(t\) has no \(D\)-neighbor in \(S\),
then any vertex of \(S\) together with \(t'\) covers \(D\).
Either possibility gives a two-element cover omitting \(t\),
contrary to \(t\in T\). The argument for \(t'\) is the same.
Write \(\varepsilon=1\) if \(tt'\in E(D)\), and \(\varepsilon=0\)
otherwise. Then \(d_D(a)=h_a+\varepsilon\) for \(a\in T\), and
\(e(D)=h_t+h_{t'}+\varepsilon\).

Suppose first that \(h_t\ge3\), after interchanging \(t,t'\) if
necessary. The bound \(d_D(t)\le3\) gives \(h_t=3\) and
\(\varepsilon=0\). Since \(t'\) is anticomplete in \(G\) to \(S_t\),
we have \(\omega(G[N_G(t)\cap A])\le\max\{1,s-3\}\le s-2\).
By Lemma~\ref{lem:trees}(ii), \(t\) is adjacent in \(G\) to every vertex in every tree component of \(G[B]\). If \(s\ge4\),
choose any \(u\in N_D(t)\cap S\). If \(s=3\), choose
\(u\in N_D(t')\cap S\), which is nonempty. In the latter case
\(S_t=\varnothing\), so \(u\) is also a \(D\)-neighbor of \(t\),
and \(t'\) is excluded from the common neighborhood of \(t,u\).
In either case \(\omega_{tu}\le s-3\), so a common \(K_s\)
for \(t,u\) uses at least three vertices of \(B\), all in a
component with a cycle. Now \(q_t\ge3+\ell\) and
\(q_{t'}\ge h_{t'}\), giving \(Q\ge e(D)+\ell\).

It remains to consider \(h_t=h_{t'}=2\), which gives
\(s\in\{3,4\}\). For \(a\in T\), the clique number of
\(G[N_G(a)\cap A]\) is at most \(s-2\), since \(|S_a|=s-2\)
and the other vertex of \(T\) has no neighbors in \(S_a\).
By Lemma~\ref{lem:trees}(ii), both vertices of \(T\) are
complete to every tree component of \(G[B]\). Choose \(u\in N_D(t)\cap S\).
A common \(K_s\) for \(t,u\) contains two adjacent vertices of \(B\).
If their component contains a cycle, then \(q_t\ge\ell+2\) and
\(q_{t'}\ge2+\varepsilon\). If their component is a tree, it
contributes at least four to \(Q\), and the other trees
contribute at least two each. In this case \(Q\ge2\ell+2\)
and \(Q\ge4+2\varepsilon\). Averaging these two lower bounds yields
\(Q\ge \frac12\bigl((2\ell+2)+(4+2\varepsilon)\bigr)=3+\varepsilon+\ell\).
Since \(e(D)=4+\varepsilon\), both alternatives establish
\eqref{eq:trees}.
This completes the proof of \eqref{eq:trees} and hence of
\(e(G)\ge L\) in Case~2.

\medskip
\noindent\textbf{Case 3.} \(\boldsymbol{j\ge2}\).
We return to \eqref{eq:mainbound}, where \((j/2-1)b\ge0\). Since \(\tau(D_0)\le j\) and
\(\Delta(D_0)\le\min\{j,b\}\), summing degrees over a minimum
vertex cover gives \(e(D_0)\le\tau(D_0)\min\{j,b\}\).
For fixed \(j\), the term \(\binom{i}{2}=\binom{j+c}{2}\)
increases with \(c\). We consider \(c\ge2\), \(c=1\) and \(c=0\) in turn.

Suppose first that \(c\ge2\). Substituting \(i\ge j+2\) and
\(e(D_0)\le j\min\{j,b\}\) into \eqref{eq:mainbound} yields
\(e(G)-L\ge \binom{j+2}{2}+(j/2-1)b-j\min\{j,b\}\).
The right-hand side decreases up to \(b=j\) and is nondecreasing
thereafter. Its minimum is \(j/2+1\).
Next suppose that \(c=1\), so \(i=j+1\). If \(\tau(D_0)\le j-1\),
then using \(e(D_0)\le(j-1)\min\{j,b\}\) in \eqref{eq:mainbound} gives
\(e(G)-L\ge \binom{j+1}{2}+(j/2-1)b-(j-1)\min\{j,b\}\).
Again the minimum occurs at \(b=j\), where the right-hand side
equals \(j/2\).

Still assuming \(c=1\), suppose now that \(\tau(D_0)=j\).
Since \(e_\times\le b\), \eqref{eq:hajnal} gives \(s\le j+b\).
If \(b\le j\), then \(b(s-i+2)\le b(b+1)\le i(i-1)\), so
\eqref{eq:handshake} applies. For \(j\ge3\) and \(b\ge j+2\),
the first two terms on the right of \eqref{eq:mainbound} satisfy
\(\binom{j+1}{2}+(j/2-1)b \ge j^2+j/2-2\ge j^2-1/2\).
Since \(e(D_0)\le j^2\), \eqref{eq:mainbound} and integrality
give \(e(G)\ge L\).

The remaining possibilities have \(b=j+1\) or \(j=2\), in
which case the first two terms of \eqref{eq:mainbound} sum to
at least \(j^2-1\). As \(e(D_0)\le j^2\), only one value needs further consideration, namely \(e(D_0)=j^2\).
By Lemma~\ref{lem:min-cover}, \(D_0\) consists of \(K_{j,j}\)
and \(s-j\) isolated vertices. Each isolated vertex is a
\(D\)-neighbor of the single vertex in \(T\).
Choose \(u,w\) in different parts of the \(K_{j,j}\).
Every vertex of \(W_{uw}=A\cap N_G(u)\cap N_G(w)\) is either isolated in
\(D_0\) or the single vertex of \(T\). Since that vertex is
nonadjacent in \(G\) to all the isolates,
\(\omega_{uw}\le\max\{s-j,1\}\le s-2\).
By Lemma~\ref{lem:common-clique}, \(P\ge2\), so
\eqref{eq:mainbound} gives \(e(G)-L\ge-1+P/2\ge0\).

We have now proved the bound whenever \(T\ne\varnothing\).
Suppose henceforth that \(c=0\), so \(D_0=D\) and \(j=i\).
The estimate for \(e(D)\) is sufficient unless \(\tau(D)\)
is one of \(i-1,i\). Indeed, if \(\tau(D)\le i-2\), we use \(e(D)\le(i-2)\min\{i,b\}\)
in \eqref{eq:mainbound} to obtain
\(e(G)-L\ge \binom{i}{2}+(i/2-1)b-(i-2)\min\{i,b\}\).
The right-hand side is minimized at \(b=i\), where it equals \(i/2\).

Suppose \(\tau(D)=i-1\) and \(i\ge3\). Using \(e(D)\le(i-1)\min\{i,b\}\) and
omitting \(P/2\) from \eqref{eq:mainbound} gives a bound that
is decreasing up to \(b=i\) and increasing thereafter.
At \(b=i-1\) it equals \(0\), and at \(b=i+2\) it equals
\(i/2-2\ge-1/2\). These bounds cover \(b\le i-1\) and \(b\ge i+2\).

It remains to handle \(b=i\) and \(b=i+1\). In both cases we retain
the term \(P/2\) and measure how close \(e(D)\) is to \(i(i-1)\).
Set \(\eta=i(i-1)-e(D)\ge0\). When \(b=i\), \eqref{eq:mainbound}
becomes \(e(G)-L\ge\eta-i/2+P/2\), which suffices if \(i-2\eta\le1\).
Otherwise, applying \eqref{eq:twins} to a minimum vertex cover
of \(D\) of size \(t=i-1\) gives an
independent set of at least \(i-1-\eta\ge2\) vertices of degree \(i\).
Lemma~\ref{lem:degree-in-cover} then gives \(P\ge i-1-\eta\), so
\(e(G)-L\ge(\eta-1)/2\ge-1/2\).
When \(b=i+1\), \eqref{eq:mainbound} gives
\(e(G)-L\ge\eta-1+P/2\). This suffices if \(\eta\ge1\), and
if \(\eta=0\) the same cover argument gives \(P\ge i-1\ge2\).

We finish the case \(\tau(D)=i-1\) by considering \(i=2\). Since \(\tau(D)=1\) and \(\Delta(D)\le2\),
\(D\) is a star with at most two edges, together with possible
isolated vertices. Equation~\eqref{eq:mainbound} gives the
claim if \(e(D)\le1\). If \(D\) has two edges, write \(a\) for
the center and \(u,w\) for the leaves. Suppose \(e(G)<L\).
Since \(e(G)-L\ge-1+P/2\) by \eqref{eq:mainbound}, integrality
forces \(P=0\). Thus \(|R_x|=2\) for every \(x\in B\) and
\(2e(G[B])\ge2b\) by \eqref{eq:degree}. On the other hand,
\eqref{eq:exact} gives \(e(G[B])-b-1=e(G)-L\le-1\).
We conclude that \(e(G[B])=b\) and every vertex of \(G[B]\)
has degree two.

Let \(Z=A\setminus\{a,u,w\}\), the set of \(s-1\) isolated
vertices of \(D\). Each \(z\in Z\) has a nonneighbor \(x_z\in B\)
in \(G\), since otherwise \(z\) would be universal.
The set \(R_{x_z}\) is a two-element cover containing \(z\),
so \(R_{x_z}=\{a,z\}\). A common \(K_s\) for \(a,x_z\) uses
at most \(s-2\) vertices of \(A\) and thus contains both
neighbors of \(x_z\) in \(B\). They are adjacent to each other
and to \(a\), so the component of \(G[B]\) containing \(x_z\) is a triangle whose
other two vertices are adjacent to \(a\).
For distinct \(z,z'\in Z\), the vertices \(x_z,x_{z'}\) share
only \(s-1\) neighbors in \(A\). If they are nonadjacent, a
common \(K_s\) requires a common neighbor in \(B\).
Thus \(x_z\) and \(x_{z'}\) lie in the same component of \(G[B]\).
Yet \(x_z\) and \(x_{z'}\) are distinct because
\(R_{x_z}\ne R_{x_{z'}}\), and both are nonadjacent to \(a\) in \(G\).
This contradicts the fact that \(x_z\) is the only vertex of its
triangle nonadjacent to \(a\).

The only remaining possibility is \(\tau(D)=i\).
By Lemma~\ref{lem:min-cover}, \(3\le s\le i\). We treat \(i\ge5\) first, since the degree
bound and the cover estimate then suffice for complementary ranges
of \(b\). If \(i\ge5\) and \(b\le i+4\), we use
\eqref{eq:handshake}, since
\(b(s-i+2)\le2(i+4)\le i(i-1)\).
For \(i\ge5\) and \(b\ge i+5\), the factor \(i/2-1\) is positive. Using \(b\ge i+5\) and \(e(D)\le i^2\) in
\eqref{eq:mainbound}, we obtain
\(e(G)-L\ge\binom{i}{2}+(i/2-1)(i+5)-i^2=i-5\).

We next consider \(i=4\). Since \(e(D)\le16\),
\eqref{eq:mainbound} gives \(e(G)-L\ge b-10\), covering
\(b\ge10\). The degree bound \eqref{eq:handshake} covers
\(b(s-2)\le12\). Therefore \(s=3\) is settled and, for \(s=4\),
it remains to consider \(b\in\{7,8,9\}\).
For these three values of \(b\), writing \(\eta=16-e(D)\) gives
\(e(G)-L\ge b-10+\eta+P/2\).
We may assume \(\eta<10-b\). Applying Lemma~\ref{lem:degree-in-cover}
to a minimum vertex cover of \(D\) of size four gives an independent
set of at least \(4-\eta\ge2\) vertices of degree four in \(D\).
The same lemma then gives \(P\ge4-\eta\), and hence
\(e(G)-L\ge b-8+\eta/2\). This is at least \(-1/2\) unless
\(b=7\) and \(\eta=0\). In that last case \(e(D)=16\) and
Lemma~\ref{lem:min-cover} gives \(D=K_{4,4}\).
By \eqref{eq:bipartite-incidences}, \(P\ge16\), which settles
the case \(i=4\) by \eqref{eq:mainbound}.

\smallskip
\noindent\textit{The six-vertex subcase of Case~3.}
It remains to consider \(c=0\) and \(\tau(D)=i=3\).
Since \(3\le s\le i\),
we have \(s=3\). Thus \(D\) has six vertices and maximum degree at
most three, so \(e(D)\le9\). Moreover, \(D\) has no isolated vertex.
Indeed, such a vertex would belong to no minimum cover and hence
to none of the sets \(R_x\), making it universal in \(G\).
By \eqref{eq:handshake} we may assume \(b\ge4\).
For these parameters, \eqref{eq:mainbound} reduces to
\begin{equation}\label{eq:six-bound}
e(G)-L\ge \frac{b+P}{2}+3-e(D).
\end{equation}

By integrality, it suffices to show that \(b+P\ge2e(D)-7\).
The two extreme ranges follow immediately. If \(e(D)\le5\), then
\(b+P\ge4\ge2e(D)-7\). If \(e(D)=9\), Lemma~\ref{lem:min-cover}
gives \(D=K_{3,3}\), and \eqref{eq:bipartite-incidences} yields
\(P\ge9\). For the remaining values \(6\le e(D)\le8\), we use
the identity \(W_{yz}=A\setminus(N_D(y)\cup N_D(z))\) for
\(yz\in E(D)\). In particular, an edge with \(W_{yz}=\varnothing\)
gives \(P\ge3\) by Lemma~\ref{lem:common-clique}.

Suppose \(e(D)=6\). We seek an edge \(yz\) with \(\omega_{yz}\le1\),
since Lemma~\ref{lem:common-clique} then gives \(P\ge2\).
If \(\Delta(D)\le2\), the degree sum forces \(D\) to be \(2\)-regular.
The graph \(2K_3\) has vertex cover number four, so \(D=C_6\).
For any edge \(yz\) of this cycle the two vertices of \(W_{yz}\)
are adjacent in \(D\), giving \(\omega_{yz}=1\).

Otherwise, choose \(y\) with \(d_D(y)=3\). If some \(z\in N_D(y)\)
has a neighbor in \(D\) outside \(N_D[y]\), then
\(|N_D(y)\cup N_D(z)|\ge5\), so \(|W_{yz}|\le1\).
If no such \(z\) exists, there are no edges of \(D\) between
\(N_D[y]\) and the two remaining vertices. Since neither of these
vertices is isolated, they are adjacent in \(D\). For every
\(z\in N_D(y)\), they form \(W_{yz}\), so again \(\omega_{yz}=1\).

It remains to consider \(7\le e(D)\le8\). If \(\omega_{uw}\le1\)
for every edge \(uw\) of \(D\), then Lemma~\ref{lem:incidence}
gives \(3P\ge2e(D)\). Thus \(P\ge5\) when \(e(D)=7\) and \(P\ge6\)
when \(e(D)=8\). In either case \(b\ge4\) gives the desired bound.
Otherwise, choose an edge \(uw\) with \(\omega_{uw}\ge2\) and two
vertices \(a,z\in W_{uw}\) adjacent in \(G\). The only edge of
\(D[\{u,w,a,z\}]\) is \(uw\). Denoting the other two vertices of \(D\) by
\(x,y\), we obtain \(7\le e(D)\le1+d_D(x)+d_D(y)\le7\).
Equality holds throughout, so \(e(D)=7\), both \(x\) and \(y\)
have degree three in \(D\), and \(xy\notin E(D)\), since otherwise
the edge \(xy\) would be counted twice.

We can now determine the neighborhoods of \(x\) and \(y\).
Lemma~\ref{lem:degree-in-cover} gives \(N_D(x)=N_D(y)\).
Both \(a\) and \(z\) belong to this common neighborhood, since
otherwise one of them would be isolated in \(D\). Interchanging
\(u,w\) if necessary, we may assume \(N_D(x)=N_D(y)=\{a,z,u\}\).
The degree bound then forces \(N_D(u)=\{w,x,y\}\). Hence
\(W_{xu}=\varnothing\), giving \(P\ge3\) and
\(b+P\ge7=2e(D)-7\). This establishes \(b+P\ge2e(D)-7\) in all
cases. Substituting into \eqref{eq:six-bound} yields
\(e(G)-L\ge-1/2\), and integrality completes the proof of
\(e(G)\ge L\).

\medskip
\noindent\textbf{Sharpness.}
For \(n\ge2r\), we use the construction of
He et al.~\cite[Theorem~1.7]{HLQX}. Let \(C\) and \(I\) be disjoint
sets of sizes \(r\) and \(n-r\), respectively. Since \(|I|\ge|C|\),
there is a surjection \(\phi:I\to C\). Make \(C\) a clique and
\(I\) an independent set, and give each \(x\in I\) the neighborhood
\(C\setminus\{\phi(x)\}\). Every \(x\in I\) is nonadjacent to
\(\phi(x)\), and surjectivity ensures that each vertex of \(C\)
has a nonneighbor in \(I\). Thus no vertex is universal.

For distinct \(x,y\in I\), the set \(C\setminus\{\phi(x),\phi(y)\}\)
is a clique of at least \(r-2\) common neighbors. For \(x\in I\),
the vertices of \(C\setminus\{\phi(x)\}\) form a clique of \(r-1\)
common neighbors of \(x\) and \(\phi(x)\). These two types of
nonedges exhaust all possibilities, so the graph is
\(K_r\)-semi-saturated. It has \(\binom{r}{2}\) edges within \(C\)
and \(r-1\) edges incident with each vertex of \(I\), for a total
of \(\binom{r}{2}+(r-1)(n-r)=(r-1)n-\binom{r}{2}\) edges.
\end{proof}

\section{Proof of the Zhang--You--Zhao conjecture}\label{sec:transfer}

We first establish a reduction for \(K_s\vee F\) with \(F\)
an arbitrary graph without isolated vertices and with at least one
edge. We write \(n=m+s\) and induct on \(s\) with \(m\) fixed.
If the \(K_s\vee F\)-saturated graph has a universal vertex, Lemma~\ref{lem:peel} gives
the induction step. Otherwise, following the approach of
He et al.~\cite[Theorem~1.9]{HLQX}, we apply
Theorem~\ref{thm:semi} to bound the number of edges. The difference
between this bound and the number of edges in the join of \(K_s\)
with an extremal \(m\)-vertex \(F\)-saturated graph also yields a structural
conclusion for graphs with slightly more than the minimum number
of edges.

\begin{proposition}\label{prop:transfer}
Let \(F\) have at least one edge and no isolated vertices. For
\(m\ge\max\{3,|V(F)|\}\), put \(f=\sat(m,F)\). Suppose that
\(f\le m-1\) and that \(\sat(m+2,K_2\vee F)=1+2m+f\). Then
\begin{equation}\label{eq:transfer}
\sat(m+s,K_s\vee F)=\binom{s}{2}+sm+f
\qquad (s\ge2).
\end{equation}
Moreover, let \(s\ge3\) and let \(G\) be a \(K_s\vee F\)-saturated
graph of order \(m+s\) with \(q\) edges more than the minimum.
If \(0\le q<m-1-f\), then \(G\cong K_{s-2}\vee H\), where \(H\)
is a \(K_2\vee F\)-saturated graph on \(m+2\) vertices with
\(1+2m+f+q\) edges.
\end{proposition}

\begin{proof}
Joining \(K_s\) to an \(m\)-vertex \(F\)-saturated graph with \(f\)
edges gives the upper bound by repeated application of
Lemma~\ref{lem:peel}. For the lower bound, fix \(m\) and induct on
\(s\), using the assumed value for \(s=2\).
Let \(s\ge3\) and let \(G\) be a \(K_s\vee F\)-saturated graph of
order \(n=m+s\). If \(u\) is universal in \(G\), then \(G-u\) is
\(K_{s-1}\vee F\)-saturated on \(m+s-1\) vertices. The induction
hypothesis gives
\[
e(G)\ge n-1+\binom{s-1}{2}+(s-1)m+f
     =\binom{s}{2}+sm+f .
\]

Now suppose that \(G\) has no universal vertex. For every nonedge
\(xy\) of \(G\), every copy of \(K_s\vee F\) in \(G+xy\) must use
\(xy\). Let \(X,Y\) be the vertex sets corresponding to \(K_s,F\)
in such a copy. Choose an edge \(ab\) of the copy of \(F\) as follows.
If \(x,y\in X\), any edge of that copy suffices. If \(x,y\in Y\),
take \(ab=xy\). Otherwise, assume \(y\in Y\) and choose an edge
incident with \(y\) in the copy of \(F\), which exists since \(F\)
has no isolated vertices. In all three cases, \(X\cup\{a,b\}\)
induces a \(K_{s+2}\) in \(G+xy\) containing \(xy\).
Thus \(G\) is \(K_{s+2}\)-semi-saturated.
Theorem~\ref{thm:semi} applies since \(s+2\ge5\) and \(n\ge s+3\), giving
\[
e(G)\ge (s+1)n-\binom{s+2}{2}
     =\binom{s}{2}+sm+m-1\ge\binom{s}{2}+sm+f .
\]
This proves \eqref{eq:transfer}.

For the structural assertion, the preceding argument shows that
every \(K_s\vee F\)-saturated graph of order \(m+s\) without a
universal vertex has at least \(m-1-f\) edges above the minimum.
Hence \(q<m-1-f\) guarantees a universal vertex. Deleting it
removes \(m+s-1\) edges, exactly the difference between the two
minima in \eqref{eq:transfer} for \(s\) and \(s-1\). Thus \(q\),
like \(m\) and \(f\), is unchanged. As long as the current clique order is at least three, the same
bound on \(q\) guarantees another universal vertex. Applying
Lemma~\ref{lem:peel} successively reduces the clique order to two. The remaining graph \(H\) has \(1+2m+f+q\) edges, and restoring
the deleted vertices gives \(G\cong K_{s-2}\vee H\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set \(m=n-s\). Since \(m\ge a_k\ge k\), Theorem~\ref{thm:basecase} yields
\(\sat(m+2,K_2\vee P_k)=1+2m+\sat(m,P_k)\).
Moreover, \eqref{eq:path-values} implies \(\sat(m,P_k)\le m-1\).
Thus \(F=P_k\) satisfies both hypotheses of
Proposition~\ref{prop:transfer}, and \eqref{eq:main} follows.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:structure}]
Since \(0<m-1-\sat(m,P_k)\), Proposition~\ref{prop:transfer} with \(q=0\) reduces
each extremal graph for \(K_s\vee P_k\) to a minimum-edge \(K_2\vee P_k\)-saturated
graph on \(m+2\) vertices by removing \(s-2\) universal vertices.
The characterization in Theorem~\ref{thm:basecase} applies because
\(m+2\ge10\), so the remaining graph is isomorphic to \(K_2\vee F\) for a minimum-edge
\(m\)-vertex \(P_k\)-saturated graph \(F\). Restoring the deleted
vertices gives \(K_s\vee F\). Conversely, every such join is
\(K_s\vee P_k\)-saturated by Lemma~\ref{lem:peel}, and its edge count
equals the right-hand side of \eqref{eq:main}.
\end{proof}
\paragraph*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process.} During the preparation of this manuscript, the authors used GPT-6.1 Sol to assist in discussing proof strategies. The authors reviewed and edited the manuscript, verified the mathematical arguments, and take full responsibility for the published article.

\paragraph*{Declaration of competing interest.} The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\paragraph*{Data availability.} This manuscript has no associated data.
\begingroup
\raggedright
\bibliographystyle{abbrv}
\bibliography{saturation}
\endgroup

\end{document}